\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[shortlabels]{enumitem}
\usepackage[hidelinks]{hyperref}
\setlist{itemsep=1pt,topsep=3pt}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\Pb}{\mathbb P}

\title{Zero-Temperature Ising Dynamics on One-Dimensional Graphs:\\ Every Spin Flips Infinitely Often at Every Density}
\hypersetup{pdftitle={Zero-Temperature Ising Dynamics on One-Dimensional Graphs: Every Spin Flips Infinitely Often at Every Density},pdfauthor={Sebastian Senge}}
\author{Sebastian Senge\\ Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We study the zero-temperature Glauber dynamics of the Ising model on connected graphs with vertex set $\Z$ that have bounded degree and are invariant under a translation. The initial spins are independent with density $p$ of $+1$. A graph has the shrink property if every finite set of vertices contains a vertex with at least as many neighbours outside the set as inside. It is known that with this property almost surely every spin flips infinitely often if $p=\frac12$, and this was conjectured for every $p\in(0,1)$. We prove the conjecture. Even more, almost surely every finite set of vertices is entirely $+1$ at arbitrarily late times and entirely $-1$ at arbitrarily late times. Hence, for every $p\in(0,1)$, all spins flip infinitely often if and only if the graph has the shrink property.
\end{abstract}

\section{Introduction}

Let $G=(\Z,E)$ be a connected graph of finite maximum degree that is invariant under $x\mapsto x+L$ for some $L\ge1$. Examples are $\Z$ with an edge between any two integers whose distance lies in a fixed finite set, and ladders. Each vertex has a spin $\pm1$. The initial spins are independent and equal to $+1$ with probability $p$. Each vertex carries an independent Poisson clock of rate $1$. When it rings, the vertex takes the spin of the strict majority of its neighbours, and at a tie it takes either spin with probability $\frac12$. So a spin flips at rate $1$, $\frac12$ or $0$ if the flip lowers the energy, keeps it or raises it. This is the zero-temperature limit of the Glauber dynamics of the Ising model.

A basic question is whether the spins settle. A system is of \emph{Type~I} if almost surely every vertex flips infinitely often. The graph $G$ has the \emph{shrink property} if every finite nonempty set $S\subset\Z$ contains a vertex with at least as many neighbours outside $S$ as in $S$. If $G$ does not have this property, then there is a finite set in which each vertex has more neighbours inside than outside. Such a set is entirely $+1$ at time $0$ with positive probability, and then it never changes.

On $\Z$ with edges between neighbours the system is of Type~I for every $p\in(0,1)$ \cite{NNS}, see \cite{DS}. There the interfaces between $+1$ and $-1$ are coalescing random walks. For the class of graphs considered here, it is shown in \cite{DS} that for $p=\frac12$ the system is of Type~I if and only if $G$ has the shrink property. The proof uses that for $p=\frac12$ a fixed window is entirely $+1$ with a probability that is bounded below at all times. For planar graphs with a planar form of the shrink property Type~I is known for $p=\frac12$ \cite{DL}. It is also shown in \cite{DL}, for every $p$ and in every dimension, that with the shrink property the cluster of equal spins at a given vertex grows without bound. This leaves open whether all spins settle at the more frequent value. The symmetry of $p=\frac12$ is not available for $p\ne\frac12$, and it is conjectured in \cite{DS} that the shrink property implies Type~I for every $p\in(0,1)$.

\begin{theorem}\label{thm:main}
Let $G$ have the shrink property and let $p\in(0,1)$. Almost surely, every finite set $W\subset\Z$ is entirely $-1$ at arbitrarily late times and entirely $+1$ at arbitrarily late times. In particular every vertex flips infinitely often.
\end{theorem}

\begin{corollary}
For every $p\in(0,1)$ the system is of Type~I if and only if $G$ has the shrink property.
\end{corollary}

\paragraph{Idea.} By symmetry it is enough to find $-1$ at late times, also if $-1$ is rare. We follow single intervals of $-1$ in a sea of $+1$. The ends of a long interval are interfaces with the least possible number of edges across. They move by ties only. A move and its reverse have the same rate, so an interface has no drift, and the shrink property lets it move in both directions. So an interval of fixed size grows to width $M$, and reaches a site at distance $M$, with a probability of order $1/M$. Initial intervals have a positive density. So the expected number of those within distance $Q$ that reach the origin has the order $\log Q$, and a second moment bound shows that it is of this order with a probability bounded below. Far intervals arrive late. An interval is given up when its width falls to a constant. So it is never needed to follow how small sets split or vanish.

\section{Construction}

Use the clocks above with an independent fair coin at each ring, which decides ties. The update is monotone. So configurations that are driven by the same clocks and coins stay ordered: a larger initial set of $-1$ sites leads to a larger set at all times. We call this \emph{attractivity}. We identify a configuration with its \emph{minus set}, the set of sites with spin $-1$.

Let $K$ be the largest length of an edge. For each $u\in[0,L)$ fix a path from $u$ to $u+1$. By periodicity there is an $r$ such that for all $u$ the sites $u,u+1$ are joined by a path in $[u-r,u+1+r]$. The letter $C$ denotes constants that depend on $G$ only, and on the choices of $D$ and $\ell$ in Section~\ref{sec:seeds}.

An \emph{icut} is a partition $(S,T)$ of $\Z$ into two infinite sets with finitely many cut edges. Then $S$ and $T$ are constant near each end, so one of them contains a neighbourhood of $-\infty$ and the other one a neighbourhood of $+\infty$. Let $c_0\ge1$ be the least number of cut edges of an icut. An icut is \emph{minimal} if it has $c_0$ cut edges. We read $S$ as the minus set. The icut is a \emph{right interface} if $S$ contains a neighbourhood of $-\infty$, and a \emph{left interface} otherwise.

\section{Minimal interfaces}

\begin{lemma}\label{lem:width}
There is $w_0$ such that $\max S-\min T\le w_0$ for every minimal right interface $(S,T)$. The same holds for left interfaces with $S$ and $T$ exchanged.
\end{lemma}
\begin{proof}
Let $a=\min T$, $b=\max S$ and $q=2r+2K+2$. Let $I\subset(a,b)$ be an interval of $q+1$ integers, and suppose that no cut edge has both ends in $I$. Let $I'$ be $I$ without $r$ sites at each end. Consecutive sites of $I'$ are joined by a path in $I$, so the spin is constant on $I'$. As $|I'|\ge2K+3$, no edge jumps over $I'$.

Let $I'$ be minus, and let $S_1$ be $S$ together with all sites left of $I'$. An edge with an end left of $I'$ has its other end left of $I'$ or in $I'$, so it is not cut by $S_1$. All other edges keep their status. So the cut edges of $S_1$ are cut edges of $S$. Join $a$ to the first site of $I'$ by the paths for consecutive sites and stop at the first visit to $I'$. This path starts in $T$ and ends in $S$. So it has a cut edge of $S$ with an end left of $I'$, which is not cut by $S_1$. Then $S_1$ gives an icut with fewer than $c_0$ edges, a contradiction. If $I'$ is plus, remove from $S$ all sites right of $I'$ and argue in the same way with $b$.

So each such $I$ contains both ends of a cut edge. Disjoint intervals give distinct edges, so $(a,b)$ contains at most $c_0$ disjoint ones, and $b-a\le(c_0+1)(q+1)+2$.
\end{proof}

Hence there are finitely many minimal icuts up to translation by $L$. For a right interface let $V=|S\cap[1,\infty)|-|T\cap(-\infty,0]|$, and for a left interface $U=|T\cap[1,\infty)|-|S\cap(-\infty,0]|$. Translation by $L$ adds $L$ to $U$ and $V$. By Lemma~\ref{lem:width} there is $w_1$ such that a right interface is minus on $(-\infty,V-w_1)$ and plus on $(V+w_1,\infty)$, and a left interface is plus on $(-\infty,U-w_1)$ and minus on $(U+w_1,\infty)$.

Let $\deg_S(v)$ be the number of neighbours of $v$ in $S$. A vertex is a \emph{tie} of $(S,T)$ if $\deg_S(v)=\deg_T(v)$.

\begin{lemma}\label{lem:move}
If $G$ has the shrink property, then every minimal icut $(S,T)$ has a tie in $T$ and a tie in $S$.
\end{lemma}
\begin{proof}
Moving $v\in T$ to $S$ changes the number of cut edges by $\deg_T(v)-\deg_S(v)$, which is at least $0$ by minimality. By reflection and exchange of $S$ and $T$ it is enough to find a tie in $T$ for a right interface. Suppose that $\xi=(S,T)$ has none, so $\deg_S(v)<\deg_T(v)$ for all $v\in T$. Starting from $\xi$, move ties from $S$ to $T$, one at a time, as long as possible. All icuts met are minimal.

\emph{Case 1: this never stops.} Then there are an icut $\zeta$ in the sequence and a later one $\zeta-kL$ with $k\ge1$. The reversed moves lead from $\zeta-kL$ to $\zeta$ by moving ties from $T$ to $S$. Repeating their translates gives an infinite sequence from $\zeta$ that enlarges $S$ in each step. Translate its start to the left until its minus set $S_0$ lies in $S$, and let $S_0\subset S_1\subset\cdots$ be the sequence. As $V\to\infty$, some $S_i$ is not contained in $S$. Take the first such $i$ and let $v$ be the vertex added. Then $v\in T$, $S_{i-1}\subset S$ and $\deg_S(v)\ge\deg_{S_{i-1}}(v)=\frac12\deg(v)$, a contradiction.

\emph{Case 2: this stops} at a minimal icut $(S',T')$ with $\deg_{T'}(v)<\deg_{S'}(v)$ for all $v\in S'$. For large $k$ let $F=T\cap(S'+kL)$. It is finite and nonempty, and the places where the two icuts are not constant are more than $2K$ apart. So each $v\in F$ has all its $T$-neighbours in $F$, or all its neighbours in $S'+kL$ in $F$. In both cases $v$ has more neighbours in $F$ than outside, which contradicts the shrink property.
\end{proof}

So from every minimal right interface there is an infinite sequence of tie moves that raise $V$ by $1$ each, and one that lowers $V$. The same holds for left interfaces and $U$.

Now run the dynamics from a minimal right interface. A flip that lowers the number of cut edges is impossible. So all flips are ties at rate $\frac12$, the icut stays minimal, and each flip changes $V$ by $\pm1$. A vertex that flips has a neighbour across the cut, so it lies in $[V-w_1-K,V+w_1+K]$.

\begin{lemma}\label{lem:mart}
There is a bounded function $g$ on the minimal right interfaces, invariant under translation by $L$, such that $V_t+g(\xi_t)$ is a martingale. The same holds for left interfaces and $U$.
\end{lemma}
\begin{proof}
Consider the finite chain on classes modulo $L$. The reverse of a tie flip is a tie flip at the same vertex with the same rate and the opposite change of $V$. So the generator $\mathcal Q$ is a symmetric matrix. Let $b(\xi)$ be half the sum of the changes of $V$ over all ties of $\xi$, the drift. In the sum of $b$ over a communicating class the transitions cancel in pairs with their reverses. So $b$ is orthogonal to the kernel of $\mathcal Q$, which consists of the functions that are constant on communicating classes. As $\mathcal Q$ is symmetric, $\mathcal Qg=-b$ has a solution. Rates are bounded, so $V+g$ is a martingale, and it is square integrable at each time.
\end{proof}

Let $G_0$ be a bound for $|g|$ for both types.

\section{Seeds}\label{sec:seeds}

Let $D_0=2w_1+2K+1$. Take a left interface $\eta$ and a right interface $\xi$, both minimal, with $n:=V(\xi)-U(\eta)>D_0$. Let $S(\eta,\xi)$ be the intersection of their minus sets, a finite set. A site $v\le U+w_1+K$ has all its neighbours at most $U+w_1+2K<V-w_1$, where $\xi$ is minus, so it sees the spins of $\eta$. In the same way a site $v\ge V-w_1-K$ sees the spins of $\xi$. All other sites are minus and have only minus neighbours. So, as long as $n>D_0$, the dynamics started from the minus set $S(\eta,\xi)$ is the pair of the two interface dynamics, and the flips of the two are in disjoint regions.

Choose $D_1$ such that every interval of $D_1$ integers contains a set $S(\eta',\xi')$ with $n'>D_0$. Fix
\[D\ge\max\{D_0,\;2G_0+1,\;2w_1+1+D_1\},\]
a pair $(\eta_0,\xi_0)$ with $n=\ell\ge D+4G_0+1$, and $F_0=S(\eta_0,\xi_0)$. For $x\in L\Z$ the \emph{seed at $x$} is the pair started from the translate of $(\eta_0,\xi_0)$ by $x$, driven by the clocks and coins, and killed at the first time $\zeta$ with $n=D$. Note that $n$ changes by $\pm1$. If $x+F_0$ is initially entirely $-1$, then up to time $\zeta$ the seed lies in the true minus set, by attractivity.

Put $A=U+g(\eta)$, $B=V+g(\xi)$ and $w=B-A$. Up to $\zeta$, $A$ and $B$ are martingales that never jump at the same time, $|w-n|\le2G_0$ and $w\ge D-2G_0\ge1$.

\begin{lemma}\label{lem:grow}
For $H>\ell$, $\Pb(n\text{ reaches }H\text{ before }\zeta)\ge1/(H+2G_0)$.
\end{lemma}
\begin{proof}
Let $\tau$ be the first time at which $n$ is $H$ or $D$. For $D<n<H$ there are finitely many states modulo $L$, and by Lemma~\ref{lem:move} from each of them at most $H$ flips can take $n$ to $H$. So $\tau<\infty$ almost surely. As $w$ is bounded up to $\tau$, $\E w_\tau=w_0\ge\ell-2G_0\ge D+2G_0+1$. Also $w_\tau\le D+2G_0$ if $n_\tau=D$, and $w_\tau\le H+2G_0$ otherwise. Hence $(H+2G_0)\Pb(n_\tau=H)\ge1$.
\end{proof}

\begin{lemma}\label{lem:disp}
Start the killed pair from any state with $n_0>D$. Let $\Delta$ be the supremum of $\max\{|U_t-U_0|,|V_t-V_0|\}$ over $t\le\zeta$. Then $\Pb(\Delta\ge m)\le Cn_0/m$ for all $m\ge1$.
\end{lemma}
\begin{proof}
We may assume $m\ge n_0$ and $m\ge4G_0+1$. Let $\sigma$ be the first time at which $|U-U_0|\ge m$ or $|V-V_0|\ge m$, or $\zeta$ if that is earlier. Up to $\sigma$ we have $0\le w\le n_0+2m+2G_0\le Cm$, so $\E w_{t\wedge\sigma}^2\le Cm\,\E w_{t\wedge\sigma}=Cmw_0\le Cmn_0$. Since $A$ and $B$ have no common jumps, the quadratic variation of $w$ is the sum of theirs, and
\[\E(A_{t\wedge\sigma}-A_0)^2+\E(B_{t\wedge\sigma}-B_0)^2=\E w_{t\wedge\sigma}^2-w_0^2\le Cmn_0 .\]
If the displacement reaches $m$ by time $t$, one of the two differences is at least $m-2G_0\ge m/2$ in absolute value. By Chebyshev's inequality this has probability at most $Cn_0/m$. Let $t\to\infty$.
\end{proof}

\section{Seeds that reach the origin}

A pair \emph{touches} $z$ if $U\le z<V$ at some time before $\zeta$. For $x\in L\Z$ let $a_x$ be the probability that the seed at $x$ touches $0$. Let $c_1$ bound $|U_0-x|$ and $|V_0-x|$ for the seed at $x$.

\begin{lemma}\label{lem:one}
\begin{enumerate}[(a)]
\item $a_x\le C/|x|$ for $x\ne0$.
\item For $M_0<Q$, $\sum_{x\in L\Z,\,M_0<|x|\le Q}a_x\ge\frac1L\log Q-C(M_0)$, where $C(M_0)$ does not depend on $Q$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) To touch $0$, $U$ or $V$ must move by at least $|x|-c_1$. Use Lemma~\ref{lem:disp} with $n_0=\ell$.

(b) By translation the sum is the expected number of $z\in L\Z$ with $M_0<|z|\le Q$ that are touched by the seed at $0$. The touched integers form an interval $J$ that contains $U_0$, since the ends of $[U,V)$ move by single steps and $[U,V)$ has more than one element. If $n$ reaches $H\le Q-c_1$, then $J\cap[-Q,Q]$ has at least $H$ elements, so it contains at least $H/L-1$ multiples of $L$, at most $2M_0+1$ of them in $[-M_0,M_0]$. So the number is at least $j$ as soon as $n$ reaches $H_j=L(j+2M_0+2)$, if $\ell<H_j\le Q-c_1$. By Lemma~\ref{lem:grow} the expectation is at least $\sum_j1/(H_j+2G_0)$ over these $j$.
\end{proof}

\begin{lemma}\label{lem:pair}
There are $M_*\ge4$ and $d_1\ge4$ such that for $x,y\in L\Z$ with $M_*\le|x|\le|y|$ and $d=|x-y|\ge d_1$,
\[\Pb(\text{the seeds at $x$ and $y$ both touch }0)\le\frac C{d\,|x|}.\]
\end{lemma}
\begin{proof}
Let $m_x=\lfloor\frac14\min\{d,|x|\}\rfloor$ and $m_y=\lfloor\frac14\min\{d,|y|\}\rfloor$. Let $\sigma_x$ be the first time before $\zeta$ at which the displacement of the seed at $x$ reaches $m_x$, and $\infty$ if there is none. Define $\sigma_y$ in the same way. Until $\sigma_x\wedge\zeta$ the seed at $x$ uses only clocks within distance $m_x+c_2$ of $x$, and similarly for $y$. For $d_1>4c_2$ these regions are disjoint, as $m_x+m_y+2c_2\le d/2+2c_2<d$. So $\{\sigma_x<\infty\}$ and $\{\sigma_y<\infty\}$ are independent, and by Lemma~\ref{lem:disp}
\[\Pb(\sigma_x<\infty,\;\sigma_y<\infty)\le\frac C{m_xm_y}.\]
For large $M_*$ the seed at $x$ can touch $0$ only if $\sigma_x<\infty$, and only after a further displacement of at least $|x|/2$ from its position at $\sigma_x$. The ends move by single steps, so at this time its $n$ is at most $\ell+2m_x$. The same holds for $y$. On $\{\sigma_x\le\sigma_y<\infty\}$ apply the strong Markov property of all clocks at $\sigma_y$ and Lemma~\ref{lem:disp} to the seed at $y$: the conditional probability that it touches $0$ is at most $Cm_y/|y|$. On $\{\sigma_y<\sigma_x<\infty\}$ do the same with $x$. So
\[\Pb(\text{both touch }0)\le\frac C{m_xm_y}\Bigl(\frac{m_x}{|x|}+\frac{m_y}{|y|}\Bigr)=\frac C{m_y|x|}+\frac C{m_x|y|}.\]
As $d\le2|y|$, $m_y\ge cd$ and the first term is at most $C/(d|x|)$. If $d\le|x|$, then $m_x\ge cd$ and the second term is at most $C/(d|y|)$. If $d>|x|$, then $m_x\ge c|x|$ and it is at most $C/(|x||y|)$. Both are at most $C/(d|x|)$.
\end{proof}

\begin{proposition}\label{prop:second}
There is $c'>0$ such that with probability at least $c'$ there are seeds that are initially minus and touch $0$ at arbitrarily late times.
\end{proposition}
\begin{proof}
Let $M_0\ge M_*$, and let $N$ be the number of $x\in L\Z$ with $M_0<|x|\le Q$ such that $x+F_0$ is initially entirely $-1$ and the seed at $x$ touches $0$. Let $\kappa=(1-p)^{|F_0|}>0$. The initial spins are independent of the clocks and coins, so Lemma~\ref{lem:one}(b) gives $\E N\ge\frac\kappa L\log Q-C(M_0)$.

For $\E N^2$ drop the condition on the initial spins. The pairs with $|x-y|<d_1$ contribute at most $C\sum1/|x|\le C(1+\log Q)$ by Lemma~\ref{lem:one}(a). By Lemma~\ref{lem:pair} the other pairs contribute at most
\[\sum_{|x|\le Q}\frac C{|x|}\sum_{y\ne x,\,|y|\le Q}\frac1{|x-y|}\le C(1+\log Q)^2 .\]
Here $C$ does not depend on $M_0$. By the Cauchy--Schwarz inequality $\Pb(N\ge1)\ge(\E N)^2/\E N^2$. With $Q\to\infty$ we get, for every $M_0\ge M_*$, that with probability at least $c'=\kappa^2/(CL^2)$ some initially minus seed with $|x|>M_0$ touches $0$. These events decrease in $M_0$. So with probability at least $c'$ infinitely many initially minus seeds touch $0$.

For a fixed $t$, almost surely only finitely many seeds touch $0$ before time $t$: the number of flips of a seed by time $t$ is dominated by a Poisson variable with mean $\lambda t$, where $\lambda$ depends on $G$ only, at least $|x|-c_1$ flips are needed, and the probabilities are summable in $x$.
\end{proof}

\section{Proof of Theorem~\ref{thm:main}}

When a seed touches $0$, $U\le0<V$ and $n>D$. The seed is minus on all integers strictly between $U+w_1$ and $V-w_1$. These are at least $n-2w_1-1\ge D_1$ integers, and one of them is within $w_1+1$ of $0$. So the seed contains an interval of $D_1$ integers inside $[-D-2,D+2]$. Let $\Gamma$ be the event that at arbitrarily late times the true minus set contains such an interval. By attractivity and Proposition~\ref{prop:second}, $\Pb(\Gamma)\ge c'$.

Fix a finite $W\subset\Z$. Each of the finitely many intervals of $D_1$ integers in $[-D-2,D+2]$ contains a set $S(\eta',\xi')$ with $n'>D_0$. By Lemma~\ref{lem:move} there is a finite sequence of tie flips that first raises $V$ and then lowers $U$ until the minus set contains $W$. In this sequence $n$ only grows, so each of these flips is a tie flip of the whole configuration. Let $\Lambda$ be a finite interval that contains all minus sets of the sequence and all sites within distance $K$ of them. With a probability of at least some $\delta>0$, during one unit of time the clocks in $\Lambda$ ring exactly at these sites in this order, and all coins show $-1$. Sites outside $\Lambda$ are plus with only plus neighbours throughout, so their clocks change nothing. Then the process started from $S(\eta',\xi')$ covers $W$ within this unit of time, and by attractivity so does the true minus set. Let $T_1$ be the first time at which such an interval exists, and $T_{k+1}$ the first such time after $T_k+1$. On $\Gamma$ all these stopping times are finite. The covering event after $T_k$ depends on the clocks and coins in $(T_k,T_k+1]$, is known at time $T_{k+1}$, and has conditional probability at least $\delta$ given the past of $T_k$. By the conditional Borel--Cantelli lemma, almost surely on $\Gamma$ the set $W$ is entirely $-1$ at arbitrarily late times.

Let $B$ be the event that every finite $W$ is entirely $-1$ at arbitrarily late times. There are countably many $W$, so $\Pb(B)\ge c'>0$. The event $B$ is invariant under translation by $L$, and it is a function of the initial spins, clocks and coins, which form an ergodic field. So $\Pb(B)=1$.

The dynamics is symmetric under exchange of the two spins, which replaces $p$ by $1-p\in(0,1)$. So almost surely every finite $W$ is also entirely $+1$ at arbitrarily late times.\qed

\paragraph{Remark.} The density $p$ enters only through $\kappa>0$. The proof gives no rate for the times at which a window is entirely $-1$ or entirely $+1$.

\section*{Numerical checks}
A script that enumerates the minimal interfaces of 40 periodic graphs and simulates a single seed on one graph is in the folder
\begin{center}\url{https://github.com/ssenge/LAIF/tree/main/laif/glauber-one-dimensional-graphs}.\end{center}
It tests the statements of Lemmas~\ref{lem:width} to~\ref{lem:disp}. The proof does not depend on it.

\section*{Use of AI}
The results, the proofs and the text of this paper are products of an autoresearch workflow (LAIF) in which AI models, mostly from OpenAI, Anthropic and Google, searched for, derived, checked and wrote them. The author chose the problems and is responsible for the content.

\end{document}